\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Curved intersections of self-similar sets on the line},pdfauthor={Mack Grenfell},pdfsubject={Fractal geometry and geometric measure theory},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Curved intersections of self-similar sets\\on the line\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Let $\mu$ be a self-similar probability on the line with nonsingleton
support $X$, and let $Y$ be a strongly separated self-similar set.
For a nonaffine real analytic function $F$ on an interval containing
$X$, we prove that the probability of $F(x)$ lying within distance $r$
of $Y$ is $O(r^\epsilon)$ for some $\epsilon>0$. The source may have
overlaps. If it satisfies the open set condition, the upper box
dimension of $X\cap F^{-1}Y$ is strictly less than the Hausdorff
dimension of $X$. The result applies to squaring, including at the
origin, and requires no arithmetic relation between the contraction
ratios. The proof aligns changes in several blocks of a symbolic
address and bounds their conditional dependence by an entropy
telescope.\par
\endgroup

\section{The dimension gap}

Let $X,Y\subset\R$ be the attractors of two finite families of
contracting similarities
\[
 f_i(x)=s_i x+b_i\quad(i\in I),\qquad
 g_j(y)=t_j y+c_j\quad(j\in J).
\]
Write $\alpha_i=|s_i|$ and $\beta_j=|t_j|$, all strictly between
zero and one. Assume $X$ is nonsingleton and that the first-level
pieces $g_jY$ of $Y$ are pairwise disjoint. Let $\mu$ be the
self-similar probability on $X$ with arbitrary positive weights
$(p_i)_{i\in I}$ of sum one.

\begin{theorem}\label{main}
Let $F$ be of class $C^{1+\delta}$ near $X$ for some $0<\delta\le1$.
Suppose that for some $\kappa>0$,
\begin{equation}\label{slope}
 \sup_{z\in\R}\mu\{x:|F'(x)-z|\le r\}=O(r^\kappa)
                         \qquad(r\downarrow0).
\end{equation}
Then for some $\epsilon>0$,
\begin{equation}\label{tube}
             \mu\{x:\dist(F(x),Y)\le r\}=O(r^\epsilon).
\end{equation}
In particular \eqref{tube} holds for every nonaffine real analytic
function on an open interval containing $X$.
\end{theorem}

\begin{corollary}\label{box}
Suppose the Hausdorff dimension of $X$ equals its similarity
dimension, as holds under the open set condition. If $F$ is real
analytic and nonaffine on such an interval, then
\[
            \overline{\dim}_{\rm B}(X\cap F^{-1}Y)<\dim_{\rm H}X .
\]
In particular, for the middle-thirds Cantor set $C$ the set of
$x\in C$ with $x^2\in C$ has upper box dimension strictly less than
$\log 2/\log 3$.
\end{corollary}

\topic{Context}
Feng, Huang and Rao \cite[Theorem~1.1]{FHR} relate a strict
intersection bound for smooth images to the absence of an affine
embedding under suitable separation and dimension assumptions.
This distinction matters when $Y=X$, since the identity is always
an affine embedding. Here it is the variation of the derivative of
the particular function being tested that gives the obstruction.
For another quantitative aspect of nonlinear images of self-similar
measures, concerning Fourier decay, see Banaji and Yu \cite{BY}.

In the affine problem, one can compare different extensions of a
symbolic address and make several substitutions visible at a common
later scale \cite{affine}. That argument uses inclusion of the whole
image in the target to justify simultaneous substitutions. Here even
a set of addresses of probability tending to zero must be considered.
There is no reason for arbitrary changes of letters to preserve it.

We condition on success at a small scale. If \eqref{tube} fails, the
cost in relative entropy can be made sublinear in the address length.
We find many disjoint blocks producing variation at a common scale.
For a block, the target letters can depend on all earlier source
letters. The key observation is that the earlier blocks can be
replaced by coarse records of their displacements. Once these
records are known, the finer digits have small total correlation
at most scales. This supplies all combinations of a finite number
of changes and produces a long chain of short steps in the target.

\subsection{Two preliminary bounds}

For source words use $f_u=f_{u_1}\circ\cdots\circ f_{u_n}$,
$\alpha_u=\prod_h\alpha_{u_h}$, and $p_u=\prod_h p_{u_h}$.
Use the analogous conventions for target words. The empty word
gives the identity. Let $\nu$ be the product law with weights $p_i$
on infinite source addresses, and let $x(\xi)$ be the point of
$\bigcap_n f_{\xi|n}X$ coded by $\xi$. Then $\mu$ is the image of
$\nu$ under this coding.

\begin{lemma}\label{frost}
There are $C_0,\tau>0$ such that
$\mu([z-r,z+r])\le C_0 r^\tau$ for all $z\in\R$ and $r>0$.
\end{lemma}
\begin{proof}
Choose two cylinders at a common depth $d$ with positive distance
$\ell$ between them, by shrinking about distinct points of $X$.
At any prefix $u$ with $\ell\alpha_u>2r$, at least one of these
two descendants misses the interval. Its conditional probability
is bounded below by the smaller of their two word weights.
Since $\alpha_u\ge(\min_i\alpha_i)^{|u|}$, this gives a fixed
fractional loss at each of at least $c\log(1/r)$ successive groups
of $d$ symbols, for some $c>0$ and all small $r$.
\end{proof}

For a nonaffine analytic $F$, the function $F'$ is nonconstant.
On a compact interval containing $X$ in its interior, $F''$ has
only finitely many zeros. Near each zero $z$ of order $d$, its
absolute value is bounded below by a positive multiple of
$|x-z|^d$. Integrating on either side of $z$ shows that the preimage
there under $F'$ of an interval of length $2r$ has diameter
$O(r^{1/(d+1)})$. Away from these neighbourhoods we use finitely
many intervals with $|F''|$ bounded below. Lemma~\ref{frost}
gives \eqref{slope}.

\begin{proof}[Deduction of Corollary~\ref{box}]
The similarity dimension $s$ is defined by $\sum_i\alpha_i^s=1$.
Under the open set condition, meaning that some nonempty bounded
open set has disjoint images contained in itself, $s=\dim_{\rm H}X$
\cite{Hutchinson}. Use the weights $p_i=\alpha_i^s$. Then every
ball of radius $r$ centred on $X$
has mass at least $c r^s$ for small $r$. Indeed, stop a coding of
its centre when the cylinder diameter first falls below $r$.
A maximal $r$-separated subset of $X\cap F^{-1}Y$ has disjoint
balls of radius $r/3$ whose points in $X$ all satisfy
$\dist(F(x),Y)\le(1+\Lip(F|_X))r$. By \eqref{tube} there are
$O(r^{-s+\epsilon})$ such balls. Maximality gives a cover by the
balls of radius $r$ with the same centres.
\end{proof}

\section{Conditioning at small cost}

We prove Theorem~\ref{main}. If $Y$ is a singleton, enlarge it to a
translate of the middle-thirds Cantor set. We henceforth assume
$Y$ nonsingleton. Let $\Delta>0$ be the least distance between
distinct first-level pieces and $\rho=\min_j\beta_j$. Stop a target
address at the first word $v$ with $\beta_v\le u$, for $0<u<1$.
Then $\rho u<\beta_v\le u$. Distinct pieces in this stopping
partition have distance greater than $\Delta u$, by considering
their longest common prefix. At a threshold $u\ge1$ the only
stopping word is empty.

All logarithms are to base two. Set
\[
 a=-\log\max_i\alpha_i,\qquad b=-\log\min_i\alpha_i ,
             \qquad 0<a\le b .
\]
For an address $\xi$ put $r_i=\alpha_{\xi|i}$, $R_i=-\log r_i$,
and let $S_i$ be the signed linear coefficient of $f_{\xi|i}$.
Write $x=x(\xi)$, and let $x_i$ be the point of $X$ given by the
tail after symbol $i$. In particular $x=f_{\xi|i}(x_i)$.

Suppose \eqref{tube} fails. Along some sequence of integers
$k\to\infty$ the event $\dist(F(x),Y)\le 2^{-k}$ has probability
$2^{-o(k)}$. Put $N=\lfloor k/(4b)\rfloor$. Condition $\nu$ on
this event and retain the law of the first $3N$ letters, denoted
by $W$. For each realized word $W$ fix one successful extension
and one $y\in Y$ with $|F(x)-y|\le2^{-k}$. From now on we use
these representatives. Denote the resulting law by $\Prob$.
In bits, its relative entropy on the first $3N$ letters satisfies
\begin{equation}\label{KL}
               D_{\rm KL}(\Prob_W\,\|\,\nu_W)=o(N).
\end{equation}
Indeed conditioning costs the negative logarithm of the event
probability, and passing to a marginal can only decrease the cost.

For clarity, $H(U\mid V)$ denotes discrete conditional entropy,
averaged over $V$. We use
$D_{\rm KL}(p\|q)=\sum p_i\log(p_i/q_i)$ and the chain rules for
entropy and relative entropy. Two consequences of \eqref{KL}
will be used repeatedly.
\begin{enumerate}
\item Any event of reference probability at most $2^{-cN}$,
$c>0$ fixed, determined by $W$, has probability $o(1)$ under
$\Prob$. Taking its indicator as a marginal gives the lower
bound $cN\Prob(\text{event})-1$ on \eqref{KL}.
\item If $U$ consists of any fixed selection of positions in $W$
and $O$ consists of the other positions, then for additional
finite data $C$ with $H(C\mid O)=o(N)$,
\begin{equation}\label{KLoutside}
        \E D_{\rm KL}(\Prob_{U\mid O,C}\,\|\,\nu_U)=o(N).
\end{equation}
The same bound without $C$ follows by the chain rule and independence
under $\nu$. Adding $C$ increases the left side by the conditional
mutual information $I(U;C\mid O)\le H(C\mid O)$.
\end{enumerate}

\subsection{Signed displacements}

Choose $Q$ large enough that
\[
       Q\Delta>10(1+\sup_X|F'|+\Lip(F|_X))(1+\diam X).
\]
For $N\le i\le 2N$ let $v_i$ be the target word of $y$ stopped at
$Qr_i$, and write $T_i$ for the signed linear coefficient of
$g_{v_i}$. Then
\[
                    \rho Qr_i<|T_i|\le Qr_i .
\]
For large $N$ the word $v_i$ is determined by the source prefix of
length $i$. Indeed the possible values of $y$ have diameter at most
$\Lip(F|_X)r_i\diam X+2^{1-k}<\Delta Qr_i$. The words $v_i$ are
nested, allowing repetitions.

Fix $x_*\in X$. Freeze the derivative at
$D=F'(f_{\xi|N}(x_*))$. For a block $(i,j]$ write $u$ for its
source word and $w$ for the target suffix with $v_j=v_iw$. Define
\begin{equation}\label{Z}
             Z_{ij}=D S_i f_u(0)-T_i g_w(0).
\end{equation}
These displacements add exactly on consecutive blocks by the
affine composition rule. With
\[
                  A=F(f_{\xi|N}(x_*))-D S_N x_*-g_{v_N}(0)
\]
Taylor expansion on the initial cylinder gives
\begin{equation}\label{residual}
 y-g_{v_j}(0)= A+Z_{Nj}+D S_j x_j
                  + O(r_N^{1+\delta}+2^{-k})\in T_jY .
\end{equation}
Here $Z_{NN}=0$. The membership refers to the left side, including
the full error on the right.

Choose $0<\sigma<1/2$ with $b\sigma<\delta a/4$. All blocks below
are in the time interval
\[
                  [N,N+\lfloor\sigma N\rfloor].
\]
When an integer scale $m$ satisfies $m\le R_N+\delta aN/2$, we have
\begin{equation}\label{tiny}
       r_N^{1+\delta}+2^{-k}+r_{3N}=o(2^{-m})
\end{equation}
uniformly. Indeed $r_N\le2^{-aN}$, $2^{-k}/r_N\le2^{-3bN}$
and $r_{3N}/r_N\le2^{-2aN}$.

We will use finitely many blocks, with endpoints chosen
deterministically for each $N$. Their number is bounded independently
of $N$. Let $C$ record the prefix of length $N$ and the signed
products $S_i,T_i$ at every endpoint. All products together take
only polynomially many possible values, since $|v_i|=O(N)$ and
the products depend only on letter counts. Thus \eqref{KLoutside}
applies when $U$ is any union of the blocks.

\section{Entropy in a window of scales}

For $z\in\R$ write $[z]_m=\lfloor 2^m z\rfloor$. For a block
$I_0=(i,j]$ of length $n$ write $U_{I_0}$ for its letters,
$O_{I_0}$ for all other letters of $W$, and
$B_{I_0}(m)=[Z_{ij}]_m$. We often suppress the block subscript.
The following statement will also apply with the common data $C$
of a larger fixed collection of blocks.

\begin{lemma}\label{window}
There are $B>\gamma>0$ and $c>0$ with the following property.
Suppose $n/N$ tends to a positive constant and $Bn\le\delta aN/4$.
Write
\[
          l=\lceil R_j+\gamma n\rceil,\qquad
          h=\lfloor R_j+B n\rfloor .
\]
Then, for all large $N$,
\begin{equation}\label{windowbound}
           H(B_{I_0}(h)\mid C,O_{I_0},B_{I_0}(l))\ge c n.
\end{equation}
The indices $l,h$ are determined by $C$.
\end{lemma}
\begin{proof}
First we exclude atypical derivatives. For fixed signed products
$S_i,S_j,T_i,T_j$ the source and target suffixes have lengths
$n$ and $O(n+1)$ respectively. The latter bound follows from
$|T_j/T_i|\ge\rho 2^{-bn}$ and $\max_j\beta_j<1$. Compare any
two possible pairs of suffixes $(u,w),(u',w')$. If their fine
indices at $h$ agree with the same derivative $D$, then
\begin{equation}\label{test}
 \left|D S_i\big(f_u(0)-f_{u'}(0)\big)
        -T_i\big(g_w(0)-g_{w'}(0)\big)\right|
                         \le 2 r_j 2^{-Bn}.
\end{equation}
When $|f_u(0)-f_{u'}(0)|\ge2^{-an}$ this restricts $D$ to an
interval of length at most $4\cdot2^{-(B-a)n}$, since
$r_j\le |S_i|$. Over all signed products and all these pairs
there are at most $N^{C_2}2^{C_3 n}$ intervals for constants
independent of $B$. In this count one may simply list all
numerically possible products at the given word lengths and use
the stated bound on the length of the target suffix.

Choose $B>a$ so that $\kappa(B-a)>C_3+1$. Under $\nu$ the frozen
derivative differs from $F'(x)$ by $O(2^{-\delta aN})$. This is
smaller than $2^{-(B-a)n}$ for large $N$. Thus \eqref{slope}
bounds the probability that $D$ lies in the union of the intervals
by $O(N^{C_2}2^{-n})$. Membership in this union depends only on
the first $N$ letters. By \eqref{KL} its probability under $\Prob$
is $o(1)$.

Fix $C,O_{I_0}$ outside this exception. For possible block words
with the same fine index at $h$, the values $f_u(0)$ lie within
$2^{-an}$ of one another. Each $f_uX$ is then in a common interval
of length $O(2^{-an})$, since $\alpha_u\le2^{-an}$ and $X$ is
bounded. By Lemma~\ref{frost} the total \emph{reference} probability
of these words is at most $C_4 2^{-a\tau n}$. Indeed any independent
continuation of any such word gives a point of that interval.

To transfer the bound, send words in the conditional support to
their fine indices and send all other words to a dummy symbol.
This is a well-defined function for fixed $C,O_{I_0}$, since the
entire word $W$ specifies the chosen representative. Relative
entropy decreases under this function. The conditional entropy of
the fine index is its cross entropy against the resulting reference
distribution minus the relative entropy. Thus, averaging and using
\eqref{KLoutside},
\[
                H(B_{I_0}(h)\mid C,O_{I_0})
                    \ge (1-o(1))(a\tau n-\log C_4)-o(N).
\]
On the other hand $C,O_{I_0}$ give the source prefix through $i$
and hence $A,Z_{Ni}$. By \eqref{residual} at $j$, the possible
values of $Z_{ij}$ lie in an interval of length $O(r_j)$.
Thus the conditional entropy at the coarse level $l$ is at most
$\gamma n+O(1)$. Choose $\gamma<\min(B,a\tau/2)$. The chain rule
proves \eqref{windowbound}, for instance with $c=a\tau/4$.
\end{proof}

Fix a positive integer $q_0$. For a realized value $C=c_*$ define
\[
 h_{I_0}(c_*,m)=H\big(B_{I_0}(m+q_0)\mid
                    O_{I_0}, B_{I_0}(m), C=c_*\big).
\]
This notation denotes entropy in the conditional law at $c_*$.
In particular the outside symbols and the coarse box are averaged
in that law. The indices at coarser scales are functions of those
at finer scales. Summing the entropies of the next $q_0$ digits,
we obtain for all sufficiently large $N$
\begin{equation}\label{many}
 \E\sum_{m=l}^{h} h_{I_0}(C,m)
          \ge q_0(cn-q_0)\ge \tfrac12 q_0 c n .
\end{equation}
Indeed each of the digits from $l+q_0$ through $h$ occurs $q_0$
times with its full preceding index given. The initial digits
omitted from \eqref{windowbound} cost at most $q_0$ bits.

\section{Recovering target suffixes from coarse data}

Take a fixed ordered tuple of disjoint blocks
$I_r=(i_r,j_r]$, $1\le r\le d$, in chronological order,
with $j_r\le i_{r+1}$. Each length $n_r$ satisfies the hypotheses
of Lemma~\ref{window}. Indices $l_r,h_r$ denote its window.
Write $U_r$ for its source word, $Z_r$ for its displacement,
$B_r(m)=[Z_r]_m$, and $\mathbf B(m)=(B_r(m))_{r=1}^d$.
Let $E$ consist of $C$ and all letters of $W$ outside the tuple.

\begin{lemma}\label{recover}
For a scale $m$ common to all the windows, the following hold for
all sufficiently large $N$.
\begin{enumerate}
\item Given $E$, every displacement in a gap between the blocks
or from $N$ to the first block is determined by the indices $B_s(m)$
of the preceding blocks.
\item $Z_r$ is determined exactly by $E$, $U_r$ and
$B_1(m),\dots,B_{r-1}(m)$.
\item For each $r$, the full vector $\mathbf B(m)$ is determined
by $C,O_{I_r},B_r(m)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider the partition from $N$ through $j_d$ into blocks and gaps.
For any segment $(i,j]$, compare two representatives with the same
$E$, the same coarse indices of all preceding blocks and the same
source word on this segment. Assume the preceding gaps have the
same target suffixes. Then their displacements agree. By additivity,
the two values of $Z_{Ni}$ differ by at most $d\,2^{-m}$. Since the
source word on $(i,j]$ agrees, the source tails at $i$ differ by
at most $(r_j/r_i)\diam X$. Equation~\eqref{residual} shows that
the two residuals $y-g_{v_i}(0)$ differ by at most
\[
           d\,2^{-m}+|D|r_j\diam X+O(r_N^{1+\delta}+2^{-k}).
\]
All products at the boundaries agree because they were included
in $C$. Here $2^{-m}=o(r_j)$, since $j\le j_d$ and
$m\ge R_{j_d}+\gamma n_d$. Also $m\le R_N+\delta aN/2$ by the
block length and time restrictions. Hence the displayed bound
is less than $\Delta Qr_j$ by \eqref{tiny} and the choice of $Q$.

The earlier target words $v_i$ themselves may differ. What matters
is that $T_i$ is the same signed coefficient for both. After division
by $T_i$ the two residuals are points of $Y$ within distance
strictly less than $\Delta Qr_j/|T_i|$ of one another. They therefore
have the same target suffix stopped at threshold $Qr_j/|T_i|$,
including the case of an empty suffix. This is exactly the suffix
from $i$ to $j$.

Applying this comparison at gaps in chronological order proves
part 1, since the gap words belong to $E$. Applying it at a block
with its own word supplied proves part 2 by \eqref{Z}. For part 3,
use part 2 successively on the blocks other than $r$, inserting the
given coarse index at position $r$. This uses no knowledge of $U_r$.
\end{proof}

\section{An entropy telescope}

For a finite vector $\mathbf V=(V_1,\ldots,V_d)$ write
\[
      \mathcal T(\mathbf V\mid L)=
            \sum_r H(V_r\mid L)-H(\mathbf V\mid L)
\]
for its conditional total correlation. This is the mean relative
entropy of the joint conditional law from the product of its
conditional marginals. It is nonnegative and cannot increase under
separate functions of the coordinates and $L$. For the tuple above,
\begin{equation}\label{words}
                 \mathcal T(\mathbf U\mid E)=o(N).
\end{equation}
Indeed the expected relative entropy from the product reference
law of the blocks is $o(N)$ by \eqref{KLoutside}. It equals the left
side plus the sum of the expected marginal relative entropies.

For a fixed value $E=e$ use a subscript $e$ for entropy or total
correlation in this conditional law. Let $J(e)$ be the integer
interval common to the windows, possibly empty. It depends only
on $C$.

\begin{lemma}\label{tele}
For any fixed positive integer $q$,
\begin{equation}\label{telebound}
 \E_e \sum_{m\in J(e)}
        \mathcal T_e\big(\mathbf B(m+q)\mid\mathbf B(m)\big)
        \le q\mathcal T(\mathbf U\mid E)=o(N).
\end{equation}
\end{lemma}
\begin{proof}
Fix $e$ and one nonempty residue class modulo $q$ in $J(e)$.
Let $m_0$ be its first member, $m_1$ its last and
$\mathbf V=\mathbf B(m_0)$. For $m$ in the class, put
$\mathbf B=\mathbf B(m)$ and $\mathbf B'=\mathbf B(m+q)$.
Since $\mathbf B'$ determines $\mathbf B$ and $\mathbf B$ determines
$\mathbf V$, the chain rule gives
\[
 \mathcal T_e(\mathbf B'\mid\mathbf B)
 \le \mathcal T_e(\mathbf B'\mid\mathbf V)
                  -\mathcal T_e(\mathbf B\mid\mathbf V).
\]
Indeed the joint entropy increment is exactly
$H_e(\mathbf B'\mid\mathbf B)$ and the individual increments are
$H_e(B'_r\mid B_r,\mathbf V)\ge H_e(B'_r\mid\mathbf B)$.

Summing over the class leaves at most
$\mathcal T_e(\mathbf B(m_1+q)\mid\mathbf V)$.
By Lemma~\ref{recover} at $m_0$, given $\mathbf V$ each final
index is a function of its own word. Hence this last quantity is
at most $\mathcal T_e(\mathbf U\mid\mathbf V)$. We need the further
bound
\[
             \mathcal T_e(\mathbf U\mid\mathbf V)
                      \le\mathcal T_e(\mathbf U).
\]
Such an inequality need not hold for general conditioning.
Here, given $V_{<r}=(V_1,\ldots,V_{r-1})$, the next index $V_r$
is a function of $U_r$, by Lemma~\ref{recover}. Revealing it
decreases the joint entropy and the $r$th marginal entropy by the
same amount $H_e(V_r\mid V_{<r})$. The other marginal entropies
can only decrease. This proves the bound by successive revelation.
There are at most $q$ classes. Average over $e$ to finish.
\end{proof}

\section{Aligning the scales}

We show that an arbitrarily large fixed number of blocks can each
have substantial entropy at one scale, with almost independent
refinements there.

For a positive integer $K$ use $K$ different block lengths
$n_r=\lfloor\lambda_r N\rfloor$, $1\le r\le K$. Choose the largest
fraction $\lambda_K$ less than $\min(\sigma/3,\delta a/(4B))$.
Choose the smaller positive fractions successively so that
$\gamma\lambda_{r+1}>(B+b)\lambda_r$. For each length partition
the working interval starting at $N$ into consecutive blocks of
that length, ignoring a final remainder. This is one layer.
Use the same $C$ for all layers. The total number of blocks is
bounded as $N$ grows with $K$ fixed.

At scale $m$ call a block eligible if $m$ is in its window.
There are at most $J_*=2+\lceil B/a\rceil$ eligible blocks per
layer, since consecutive end scales $R_j$ are separated by at
least $a n_r$. Any two eligible blocks in different layers are
disjoint. Indeed if $n<n'$ are their lengths and $j,j'$ their
ends, then
\[
                 R_j-R_{j'}\ge\gamma n'-Bn>bn
\]
for large $N$, so $j-n>j'$. In particular their ordering in time
is determined by their lengths.

Draw $m$ uniformly from $0$ through $\lceil3bN\rceil$,
independently of the address. This range contains all windows.
Conditional on $C,m$, choose one eligible block uniformly from
each layer that has any, independently across layers and using
no further information about the address. Put the resulting tuple
in chronological order and call it $L$. For each fixed $C,m,L$
we use the law of the address conditional only on $C$.
We continue to denote the data outside the tuple together with
$C$ by $E$.

For an integer $q_0\ge1$, in each cell given by
$(m,L,E,\mathbf B(m))$ write $H_r^*$ for the entropy of
$B_r(m+q_0)$ in that cell. An empty tuple contributes zero.
There is a constant $\zeta>0$ independent of $q_0,K$ such that
\begin{equation}\label{rich}
                   \E\sum_{r=1}^{|L|} H_r^*
                         \ge\zeta q_0 K
\end{equation}
for all sufficiently large $N$.

To see this, first fix $C=c_*,m,L$. By Lemma~\ref{recover}(3),
averaging $H_r^*$ in this conditional law gives at least
$h_{I_r}(c_*,m)$ from \eqref{many}, since $O_{I_r}$ and the
single coarse index give all the conditioning data. Then average
over the choice of tuple. Each eligible block has probability at
least $1/J_*$ of selection. Averaging also over $m,C$, the expected
contribution from a layer of length $n$ is therefore at least
\[
 \frac{\lfloor \lfloor\sigma N\rfloor/n\rfloor}
      {J_*(\lceil3bN\rceil+1)}\,\frac{q_0 c n}{2}.
\]
The layer covers at least $\sigma N/2$ letters for large $N$.
This proves \eqref{rich}, say with
$\zeta=\min(1/2,c\sigma/(16bJ_*))$.

In the same cells, for any fixed $q\ge q_0$ the mean total
correlation of $\mathbf B(m+q)$ tends to zero. In fact the
unconditional expectation here is bounded above by
\begin{equation}\label{total}
 \frac{1}{\lceil3bN\rceil+1}
 \sum_{\mathcal L}\E_e\sum_{m\in J(e)}
       \mathcal T_e(\mathbf B(m+q)\mid\mathbf B(m)),
\end{equation}
with each summand computed for its fixed tuple $\mathcal L$ and
associated outside data. This follows by bounding the conditional
probability of choosing each tuple by one and using nonnegativity.
Only disjoint tuples need be included. There are boundedly many
choices for fixed $K$, and Lemma~\ref{tele} applies to each one.
This proves the assertion. In both averages it is important that
the random choice of blocks uses only $C,m$.

\section{The chain contradiction}

Fix $q_0$ so large that $\zeta q_0\ge8$. Call a coordinate rich
in a cell if $H_r^*>2$ bits. There are at most $K$ coordinates and
each has entropy at most $q_0$. By \eqref{rich}, the expected number
of rich coordinates is at least $\zeta K/2$. With probability at
least $\zeta/4$, at least $\zeta K/4$ coordinates are rich.

Each rich coordinate has two values of its next $q_0$ digits
whose integer labels differ by at least two and whose probabilities
are both at least a constant $\omega>0$ depending only on $q_0$.
Indeed the maximum over all such pairs of the smaller probability
is continuous on the compact simplex of laws with entropy at least
two bits. Its vanishing would force support on at most two adjacent
labels. The next $q_0$ digits here mean
$B_r(m+q_0)-2^{q_0}B_r(m)$.

Choose $K$ so large that
\begin{equation}\label{chainchoice}
            \frac{(\zeta K/4)2^{-q_0}-2}{3}
                           >\frac{\diam Y}{\Delta},
\end{equation}
and then fix $q\ge q_0$ with $K2^{-q}<1/2$. Extend each of the
two chosen values on a rich coordinate to $q$ digits with marginal
probability at least $\omega 2^{-(q-q_0)}$. On each other coordinate
choose one value of marginal probability at least $2^{-q}$.
Under the product of the conditional marginals, every combination
has probability at least the fixed positive number
\[
             \min\big(\omega 2^{-(q-q_0)},2^{-q}\big)^K .
\]
By \eqref{total} and Pinsker's inequality, for large $N$ we can
choose a cell with at least $\zeta K/4$ rich coordinates in which
the total variation distance of the joint law from that product
is less than this number. Thus \emph{every} combination occurs
in this one cell.

Let $t$ be the last selected end. In \eqref{residual} at $t$,
the displacement $Z_{Nt}$ is the sum of the selected displacements
and the gap displacements. All gap terms are fixed in our cell
by Lemma~\ref{recover}. The prefix term $A$ and products $S_t,T_t$
are fixed as well. The tail $x_t$ has fixed symbols through time
$3N$, so the term $D S_t x_t$ varies by at most
$|D|\diam X\,r_{3N}$. By \eqref{tiny} this and the Taylor and
approximation errors are $o(2^{-m})$. Consequently for a fixed
offset $z$, every chosen combination gives
\[
 \dist\left(z+\sum_{r=1}^{|L|} 2^{-q}B_r(m+q),\
                   2^m T_tY\right)\le K2^{-q}+o(1)<1 .
\]
Indeed replacing each $2^m Z_r$ by its lower grid endpoint costs
at most $2^{-q}$.

Start with all the lower choices and switch the rich coordinates
one at a time to their higher choices. The sums move to the right
by at least $2^{-q_0}$ and at most one per step, since the two
coarser labels differ by at least two within the same initial box.
We obtain a chain of points in a scaled copy of $Y$, with largest
step at most three and endpoint distance at least
$(\zeta K/4)2^{-q_0}-2$. Yet every nonconstant chain in $Y$ has
endpoint distance at most $\diam Y/\Delta$ times its largest step.
To see this take the longest common prefix of all its points.
In the units of that cylinder the diameter is at most $\diam Y$,
and some consecutive pair lies in different children, at distance
at least $\Delta$. This bound is invariant under similarities.
We have contradicted \eqref{chainchoice}, proving Theorem~\ref{main}.
\hfill$\square$

\clearpage
\noindent\textbf{Scope of the estimate.}\enspace
The argument gives no sharp value of $\epsilon$. For a source with
overlaps, the bound on tube mass holds for every choice of positive
weights in the analytic case. The counting argument in
Corollary~\ref{box} then gives a strict bound below the similarity
dimension. When overlaps reduce the Hausdorff dimension, this may
give no improvement on the Hausdorff dimension itself.

\noindent{\footnotesize Preprint generated by OpenAI Codex under
Mack Grenfell's direction. The arguments have had AI checks.
No human verification or peer review is claimed.}
\end{document}